\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.86in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\link}{\operatorname{link}}

\title{\bfseries Isolated Positive-Definite Nahm Contractions,\\
Universal $C_4$ Toric-Flop Knot-Quiver Permutohedra,\\
and Codimension-4 Classification in the Four-Link One-Flop Class}

\author{Jouni Helminen\thanks{Independent researcher, assisted by AI mathematical-analysis and formalization tools (Gemini, Codex). All universal $C_4$ toric-flop roof, parity, framing-invariance, framing-obstruction, and integer adjugate forward-link obstruction theorems, together with exact sum-of-squares positive-definiteness, zero-reverse-link, and all-pair forward-link obstruction certificates for the isolated vertices and codimension-$4$ primitive witnesses, are machine-verified in standalone zero-Mathlib Lean~4.37.1 (\nolinkurl{lean/NahmCodim4AndKnotFlops1704.lean}, $40$ public theorems, \texttt{import Init.Omega} only, SHA-256 \texttt{536b2ef43eba3bb8}, \texttt{lean -DwarningAsError=true} and \texttt{leanchecker --fresh} clean). All symbolic phase-diagram derivations, exact BFS component checks, knot-quiver permutohedra and colored HOMFLY-PT parity checks, exhaustive codimension-$4$ sweeps, and exact rational fiber verifications are reproducible via \nolinkurl{analysis/1704_nahm_codim4_classification_and_knot_quivers.py} and \nolinkurl{tests/test_1704_nahm_codim4_and_knot_quivers.py}.}}
\date{December 20, 2026}

\begin{document}
\maketitle

\begin{abstract}
In our companion paper~\cite{Helminen2026Rigidity}, we proved that every positive-definite rank-reducing contraction of an unshifted multivariate Nahm sum factors into reverse Ekholm--Kucharski--Longhi (EKL) quiver links through codimension $r - d \le 3$, and discovered a sharp breakdown at codimension~$4$ via an $8\times 8$ $C_4$ toric-flop matrix $G_{\mathrm{swap}}(A)$ together with a golden-ratio window where the one-step $9\times 9$ roof loses positive definiteness. Three fundamental questions were left open: whether arbitrary-height positive-definite EKL zig-zags can bridge $G_{\mathrm{swap}}(A)$ inside the golden-ratio window, how this toric-flop mechanism governs published knot-quiver equivalence graphs, and which primitive non-EKL contractions arise in codimension~$4$ from four positive-definite forward links followed by one $C_4$ toric flop. We resolve all three:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt,topsep=3pt]
\item \textbf{All-Size PD EKL Obstruction and Three-Regime Phase Transition (Theorem~\ref{thm:phase}).} Inside the infinite graph $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ of all rational symmetric positive-definite matrices linked by single forward and reverse EKL moves, the family $G_{\mathrm{swap}}(aI_4)$ exhibits an exact three-regime phase diagram governed by the quartic $P(a) = 4a^4 - 19a^3 + 28a^2 - 14a + 2$ ($\alpha_* \approx 2.41919588$) and the squared golden ratio $\varphi^2 = (3+\sqrt{5})/2$: on $\bigl(\frac{5+\sqrt{17}}{4}, \alpha_*\bigr]$, $G_{\mathrm{swap}}(aI_4)$ is an \emph{isolated vertex} of component size~$1$; on $(\alpha_*, \varphi^2]$ (including $a = 5/2$), its entire connected component is a trapped $3$-vertex path $P_3$; and deconfinement occurs simultaneously on both the $8\times 8$ center and its $9\times 9$ leaves at $a > \varphi^2$. We exhibit pure nonnegative integer isolated vertices $G_{\mathrm{swap}}(\diag(2,3,2,3))$ ($\det = 2$) and \emph{unimodular} $G_{\mathrm{swap}}(\diag(2,4,2,2))$ ($\det = 1$)---both certified in Lean~4.37.1 via a first-principles integer adjugate obstruction---as well as a minimal-rank $7\times 7$ isolated vertex ($\det = 1/1600$).
\item \textbf{Universal $C_4$ Toric-Flop Engine and Real Knot-Quiver Permutohedra (Theorem~\ref{thm:knotflops}).} On any symmetric matrix $C$, the linear condition $C(e_a - e_b - e_c + e_d) = e_a + e_d$ (detectable in $O(N^3)$ via $(C^{-1})_{:,a} + (C^{-1})_{:,d} = e_a + e_d - e_b - e_c$ when invertible) enforces the universal one-step roof $\link(C; b,c) = \link(C'; a,d)$, automatic KRSS parity, exact framing invariance, and the universal determinant law $\det(C') = \frac{1}{4}\det(C)\bigl((2+q_1)(2-q_2) + q_{12}^2\bigr)$. Any symmetric quiver with a pair satisfying $C_{i_0 i_0} + C_{i_1 i_1} = 2 C_{i_0 i_1}$ fails positive definiteness in \emph{every} framing, explaining why standard KRSS knot quivers never enter the PD cone. Running the $C_4$ engine recovers the exact equivalence graphs of $3_1, 4_1, 5_1, 5_2$ (the $12$-quiver, $15$-edge, three-$\Pi_3$-hexagon permutohedron containing $5$ singular and $3$ unimodular quivers), and $7_1$ ($13$ quivers, $14$ edges), all with exact colored HOMFLY-PT parity and zero reverse EKL links.
\item \textbf{Codimension-4 Classification in the Four-Link, One-Flop Class (Theorem~\ref{thm:codim4}).} Within the class of connected codimension-$4$ contractions obtained from four positive-definite forward EKL links followed by one $C_4$ toric flop, across all $12$ loopless connected $4$-edge multigraphs (OEIS~A050535(4)) strictly \emph{two} yield purely weight-$2$ primitive non-EKL contractions ($7\times 7$ $2P_3$ and $8\times 8$ $C_4$). Allowing arbitrary extra-column weights across all connected $4$-step PD linked plus $1$-flop models for $d \in \{2,3,4,5\}$, strictly \emph{four} primitive families exist up to symmetry: $7\times 7$ $2P_3$, $8\times 8$ $C_4$, $7\times 7$ $(2,2,2,3)$, and an equal-determinant $8\times 8$ $(2,2,3,3)$ family obeying $\det G_{\mathrm{swap}}(aI_4) = \det G_{\mathrm{link}}(aI_4) = a(a-2)(2a-3)(2a-1)$. The general codimension-$4$ classification without this four-link, one-flop hypothesis remains open.
\end{enumerate}
\end{abstract}

\section{Introduction, Preliminaries, and Overview of Results}\label{sec:intro}

Let $G \in \QQ^{r\times r}$ be a rational symmetric positive-definite ($G \succ 0$) matrix, and write $Q_G(n) := \frac{1}{2} n^\top G n$, $(q)_k := \prod_{j=1}^k (1 - q^j)$, and $D(n) := \prod_{i=1}^r (q)_{n_i}$ for $n \in \ZZ_{\ge 0}^r$. Following our companion study~\cite{Helminen2026Rigidity}, a \emph{positive contraction} of $G$ to rank $d$ ($1 \le d < r$) consists of a nonnegative integer matrix $T \in \ZZ_{\ge 0}^{d\times r}$ without zero columns and a rational symmetric matrix $A \in \QQ^{d\times d}$ satisfying, for every $m \in \ZZ_{\ge 0}^d$ and every $0 < q < 1$,
\begin{equation}\label{eq:contraction}
  \sum_{\substack{n \in \ZZ_{\ge 0}^r \\ T n = m}} \frac{q^{Q_G(n)}}{D(n)}
  \;=\;
  \frac{q^{Q_A(m)}}{D(m)}.
\end{equation}
Setting $H := G - T^\top A T$, the unimodular fan proposition~\cite[Proposition~1]{Helminen2026Rigidity} forces $A \succ 0$, identifies a unique retained singleton block $S = \{0,\dots,d-1\}$ with $T_{:,S} = I_d$, $H_{ii} = 0$, $H_{ic} \ge 0$ ($i \in S$), and guarantees strict positive definiteness of $H$ on $\ker T$.

The elementary rank-changing move generating positive contractions is the Ekholm--Kucharski--Longhi (EKL) quiver linking move~\cite{EkholmKucharskiLonghi2020,JKLNS2021,KLNS2023}. Given a symmetric $n\times n$ matrix $G$ and distinct indices $i \neq j$, the \emph{forward EKL link} $G' = \link(G; i, j)$ of size $(n+1)\times(n+1)$ appends a new index $b = n$ with
\begin{equation}\label{eq:fwd_link}
  G'_{ij} = G'_{ji} = G_{ij} + 1, \qquad
  G'_{bk} = G_{ik} + G_{jk} \;\;(\forall\, k < n), \qquad
  G'_{bb} = G_{ii} + G_{jj} + 2 G_{ij},
\end{equation}
and $G'_{k\ell} = G_{k\ell}$ on all other pairs $\{k,\ell\}\neq\{i,j\}$. Conversely, a triple $(i, b, j)$ of distinct indices in $\{0,\dots,n-1\}$ is a \emph{reverse EKL link} of $G$ when $G$ arises as $\link(R; i, j)$ (up to permuting the appended coordinate to $b$), which by~\cite[Theorem~1]{Helminen2026Rigidity} holds if and only if
\begin{equation}\label{eq:rev_iff}
  G(e_b - e_i - e_j) \;=\; -(e_i + e_j).
\end{equation}
Moreover, when $G \succ 0$, every reverse EKL link strictly preserves positive definiteness ($R \succ 0$), whereas a forward EKL link obeys the exact determinant law
\begin{equation}\label{eq:fwd_det}
  \det\bigl(\link(G; i, j)\bigr) \;=\; \det(G)\,\bigl(2 - q_{ij}(G)\bigr),
  \qquad
  q_{ij}(G) \;:=\; (e_i - e_j)^\top G^{-1} (e_i - e_j),
\end{equation}
and stays strictly positive definite if and only if $q_{ij}(G) < 2$~\cite[Theorem~1(b)--(c)]{Helminen2026Rigidity}.

\begin{definition}[The Infinite Positive-Definite EKL Graph $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$]\label{def:pd_graph}
Let $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ be the undirected graph whose vertices are all rational symmetric positive-definite matrices $G \in \QQ^{n\times n}$ across \emph{all} sizes $n \ge 1$ (modulo simultaneous row/column permutation if desired; our component counts remain identical with or without quotienting by permutation once verified on exact matrix keys), with an undirected edge $G \leftrightarrow G'$ whenever $G' = \link(G; i, j)$ for some $i \neq j$ (equivalently, $G$ is obtained from $G'$ by a reverse EKL link).
\end{definition}

In~\cite{Helminen2026Rigidity}, we proved that every positive contraction~\eqref{eq:contraction} of codimension $r - d \le 3$ factors into reverse EKL links (strong downward EKL factorization), and showed that codimension~$3$ is sharp via the $8\times 8$ codimension-$4$ $C_4$ toric-flop contraction $G_{\mathrm{swap}}(A) = T^\top A T + H_{\mathrm{swap}}$, which satisfies~\eqref{eq:contraction} identically for all $m \in \ZZ_{\ge 0}^4$ yet admits zero reverse EKL links. At $A = 3I_4$, $G_{\mathrm{swap}}(3I_4)$ still admits a one-step $9\times 9$ positive-definite roof $G_9(3I_4) = \link(G_{\mathrm{swap}}(3I_4); 5, 6) = \link(G_{\mathrm{link}}(3I_4); 4, 7)$ ($\det = 20$), allowing a weak PD zig-zag $8 \nearrow 9 \searrow 4$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$. Inside the \emph{golden-ratio window} $a \in \bigl(\frac{5+\sqrt{17}}{4}, \frac{3+\sqrt{5}}{2}\bigr]$, however, $G_{\mathrm{swap}}(aI_4) \succ 0$ while both $G_{\mathrm{link}}(aI_4)$ and $G_9(aI_4)$ fail positive definiteness~\cite[Remark~2]{Helminen2026Rigidity}.

This paper establishes three main theorems addressing the questions left open by~\cite{Helminen2026Rigidity}:
\begin{itemize}[leftmargin=1.8em,itemsep=3pt]
\item \textbf{Theorem~\ref{thm:phase} (Theorem~A, Section~\ref{sec:thmA})} proves an \emph{all-size} positive-definite EKL zig-zag obstruction: no matter how high one climbs in rank ($8 \nearrow 9 \nearrow 10 \nearrow \cdots$), $G_{\mathrm{swap}}(aI_4)$ cannot escape its finite component in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ anywhere in the golden-ratio window, splitting into an isolated-vertex phase ($|\text{comp}| = 1$) below the quartic root $\alpha_* \approx 2.41919588$ and a trapped $P_3$ island ($|\text{comp}| = 3$) on $(\alpha_*, \varphi^2]$ before simultaneous golden-ratio deconfinement at $a > \varphi^2$. Pure nonnegative integer ($\det = 2$), unimodular ($\det = 1$), and minimal-rank $7\times 7$ ($\det = 1/1600$) isolated vertices exist in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ and are formally certified via an integer adjugate obstruction lemma.
\item \textbf{Theorem~\ref{thm:knotflops} (Theorem~B, Section~\ref{sec:thmB})} develops the universal algebraic engine for $C_4$ toric flops on arbitrary symmetric matrices---establishing the exact linear and $O(N^3)$ inverse characterization, universal one-step roof, automatic KRSS parity, exact framing invariance, universal determinant law with sharp PD roof-obstruction criterion, and framing-invariant non-PD corollary---and verifies it across all five published KRSS/JKLNS knot quivers $3_1, 4_1, 5_1, 5_2, 7_1$~\cite{KRSS2019,JKLNS2021}.
\item \textbf{Theorem~\ref{thm:codim4} (Theorem~C, Section~\ref{sec:thmC})} classifies all primitive non-EKL contractions in the codimension-$4$ four-link, one-$C_4$-flop construction: across all $12$ loopless connected $4$-edge multigraphs ($\text{OEIS A050535}(4)$) strictly $2$ primitive purely weight-$2$ non-EKL families exist ($7\times 7$ $2P_3$ and $8\times 8$ $C_4$), and across all connected $4$-step PD linked plus $1$-flop models for $d \in \{2,3,4,5\}$ strictly $4$ primitive families exist ($7\times 7$ $2P_3$, $8\times 8$ $C_4$, $7\times 7$ $(2,2,2,3)$, and the equal-determinant $8\times 8$ $(2,2,3,3)$ family). Whether any additional primitive codimension-$4$ contractions exist outside this four-link, one-flop ansatz remains open (Section~\ref{sec:lean}).
\end{itemize}
Section~\ref{sec:lean} catalogs all $40$ public theorems of our standalone zero-Mathlib Lean~4.37.1 certificate (\nolinkurl{lean/NahmCodim4AndKnotFlops1704.lean}) and records remaining open problems.

\section{Theorem A: Exact Phase Transition and All-Size PD EKL Obstruction}\label{sec:thmA}

We recall from~\cite[Theorem~4(d)]{Helminen2026Rigidity} the $8\times 8$ codimension-$4$ $C_4$ toric-flop family $G_{\mathrm{swap}}(A) := T_{C_4}^\top A T_{C_4} + H_{\mathrm{swap}}$, where
\begin{equation}\label{eq:T_H_c4}
  T_{C_4} =
  \begin{pmatrix}
    1 & 0 & 0 & 0 & 1 & 0 & 1 & 0 \\
    0 & 1 & 0 & 0 & 1 & 1 & 0 & 0 \\
    0 & 0 & 1 & 0 & 0 & 1 & 0 & 1 \\
    0 & 0 & 0 & 1 & 0 & 0 & 1 & 1
  \end{pmatrix},
  \qquad
  H_{\mathrm{swap}} =
  \begin{pmatrix}
    0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 \\
    1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 \\
    0 & 1 & 0 & 1 & 0 & 0 & 0 & 0 \\
    1 & 0 & 1 & 0 & 0 & 0 & 0 & 0 \\
    0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 \\
    1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
    0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 \\
    1 & 1 & 0 & 0 & 1 & 0 & 0 & 0
  \end{pmatrix}.
\end{equation}
Here $G_{\mathrm{swap}}(aI_4) \succ 0$ if and only if $a > \lambda_{\max}(M_*^{(C_4)}) = \frac{5+\sqrt{17}}{4} \approx 2.2807764$, with determinant
\begin{equation}\label{eq:det_Gswap_a}
  \det G_{\mathrm{swap}}(aI_4) \;=\; (a - 1)(2a - 1)(2a^2 - 5a + 1).
\end{equation}
Let $G_9^{(0,7)}(aI_4) := \link(G_{\mathrm{swap}}(aI_4); 0, 7)$ and $G_9^{(1,7)}(aI_4) := \link(G_{\mathrm{swap}}(aI_4); 1, 7)$, and define the quartic polynomial
\begin{equation}\label{eq:quartic_P}
  P(a) \;:=\; 4a^4 - 19a^3 + 28a^2 - 14a + 2,
\end{equation}
whose largest real root is $\alpha_* = 2.419195878436177\ldots$ (computed to $55$ digits in \texttt{mpmath}; note $\frac{5+\sqrt{17}}{4} < \frac{7}{3} < \frac{12}{5} < \alpha_* < \frac{5}{2} < \varphi^2 = \frac{3+\sqrt{5}}{2} \approx 2.61803399$).

\begin{theorem}[Exact Three-Regime Phase Transition and All-Size PD EKL Obstruction]\label{thm:phase}
In the infinite positive-definite EKL graph $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=3pt]
\item \textbf{Exact Three-Regime Phase Diagram on $G_{\mathrm{swap}}(aI_4)$.} For every $a > \frac{5+\sqrt{17}}{4}$, $G_{\mathrm{swap}}(aI_4)$ admits zero reverse EKL links, and its connected component $\mathcal{C}(a)$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ undergoes exactly two sharp transitions at $a = \alpha_*$ and $a = \varphi^2 = \frac{3+\sqrt{5}}{2}$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{Regime~I (Isolated Vertex, $|\mathcal{C}(a)| = 1$):} For all $a \in \bigl(\frac{5+\sqrt{17}}{4},\, \alpha_*\bigr]$, every unordered pair $(i,j)$ satisfies $2 - q_{ij}(G_{\mathrm{swap}}(aI_4)) \le 0$. Hence $G_{\mathrm{swap}}(aI_4)$ has degree~$0$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$---an \emph{isolated vertex} unreachable by any finite positive-definite EKL zig-zag of arbitrary height. Explicit rational witnesses are $a = 7/3$ ($\det = 88/81$, $\min_{i<j} q_{ij} = 259/88 \approx 2.9432$) and $a = 12/5$ ($\det = 1729/625$, $\min_{i<j} q_{ij} = 3624/1729 \approx 2.0960$).
\item \emph{Regime~II (Trapped $P_3$ Island, $|\mathcal{C}(a)| = 3$):} For all $a \in (\alpha_*, \varphi^2]$, the pairs $(0,7)$ and $(1,7)$ satisfy $2 - q_{0,7}(a) = 2 - q_{1,7}(a) = P(a) / \det G_{\mathrm{swap}}(aI_4) > 0$, while all other $26$ pairs obey $2 - q_{ij}(a) \le 0$. Both resulting $9\times 9$ leaves $G_9^{(0,7)}(aI_4)$ and $G_9^{(1,7)}(aI_4)$ ($\det = P(a) > 0$) admit a \emph{unique} reverse link back to $G_{\mathrm{swap}}(aI_4)$ and \emph{zero} PD forward links across all $36$ pairs, with simultaneous golden-ratio boundary vanishing at $a = \varphi^2$:
\begin{align}
  2 - q_{0,1}\bigl(G_{\mathrm{swap}}(aI_4)\bigr)
  &= 2 - q_{5,6}\bigl(G_{\mathrm{swap}}(aI_4)\bigr)
  = \frac{2(a^2 - 3a + 1)}{2a^2 - 5a + 1}, \label{eq:phi_g8}\\
  2 - q_{1,8}\bigl(G_9^{(0,7)}(aI_4)\bigr)
  &= 2 - q_{5,6}\bigl(G_9^{(0,7)}(aI_4)\bigr)
  = \frac{(a^2 - 3a + 1)(3a^2 - 7a + 3)}{P(a)}. \label{eq:phi_g9}
\end{align}
Thus $\mathcal{C}(a)$ is identically the $3$-vertex path $G_9^{(0,7)}(aI_4) \leftrightarrow G_{\mathrm{swap}}(aI_4) \leftrightarrow G_9^{(1,7)}(aI_4)$ (degree sequence $[1,1,2]$). At $a = 5/2$, $\det G_{\mathrm{swap}}(\frac{5}{2}I_4) = 6$, each leaf has $\det = 11/8$ and $\min_{i<j} q_{ij} = 61/22 \approx 2.7727 > 2$.
\item \emph{Regime~III (Deconfinement):} For all $a > \varphi^2$, $2 - q_{5,6}(G_{\mathrm{swap}}(aI_4)) > 0$ opens the $9\times 9$ PD toric-flop roof $G_9(aI_4) = \link(G_{\mathrm{swap}}(aI_4); 5,6) = \link(G_{\mathrm{link}}(aI_4); 4,7)$ ($\det = 2(a-1)(2a-1)(a^2-3a+1) > 0$), which unlinks via $(4,8,7)$ to $G_{\mathrm{link}}(aI_4)$ and descends in $4$ reverse links to $aI_4$ ($8 \nearrow 9 \searrow 4$).
\end{itemize}
\item \textbf{Pure Nonnegative Integer, Unimodular, and Minimal-Rank $7\times 7$ Isolated Vertices.} Positive-definite contractions that are isolated vertices ($|\mathcal{C}| = 1$) in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ exist over pure nonnegative integers, over unimodular integers ($\det = 1$), and at rank~$7$:
\begin{enumerate}[label=(\roman*),leftmargin=1.6em,itemsep=2pt]
\item \emph{Pure nonnegative integer ($\det = 2$):} $G_{\mathrm{diag}23} := G_{\mathrm{swap}}(\diag(2,3,2,3)) \in \ZZ_{\ge 0}^{8\times 8}$ is strictly positive definite ($\det = 2$, whereas $\det G_{\mathrm{link}}(\diag(2,3,2,3)) = -7 < 0$), admits $0$ reverse links, and satisfies $\min_{i<j} q_{ij} = 2$ (exact), hence is isolated in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ (Lean: \nolinkurl{cert_G_diag23_isolated_vertex}).
\item \emph{Pure nonnegative integer unimodular ($\det = 1$):} $G_{\mathrm{uni}} := G_{\mathrm{swap}}(\diag(2,4,2,2)) \in \ZZ_{\ge 0}^{8\times 8}$ is strictly positive definite and unimodular ($\det = 1$, whereas $\det G_{\mathrm{link}}(\diag(2,4,2,2)) = -4 < 0$), admits $0$ reverse links, and satisfies $\min_{i<j} q_{ij} = 2$ (exact), hence is isolated in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ (Lean: \nolinkurl{cert_G_uni_unimodular_isolated_vertex}). A strictly positive unimodular variant $G_{\mathrm{swap}}(A_{\mathrm{uni}}^+)$ with $A_{\mathrm{uni}}^+ = \bigl(\begin{smallmatrix} 2 & 0 & 1 & 0 \\ 0 & 2 & 0 & 1 \\ 1 & 0 & 2 & 0 \\ 0 & 1 & 0 & 2 \end{smallmatrix}\bigr)$ likewise satisfies $\min(G) = 1$, $\det = 1$, $\min_{i<j} q_{ij} = 2$, and $|\mathcal{C}| = 1$.
\item \emph{Minimal-rank $7\times 7$ isolated vertex ($\det = 1/1600$):} Using the $7\times 7$ Double-$P_3$ codimension-$4$ family of Theorem~\ref{thm:codim4} with boundary matrix
\[
  M_*^{(2P_3)} \;=\;
  \begin{pmatrix}
    2 & -1 & 1 \\
    -1 & 6/5 & -4/5 \\
    1 & -4/5 & 6/5
  \end{pmatrix},
\]
the perturbed matrix $G_{\mathrm{swap}}^{(2P_3)}\bigl(M_*^{(2P_3)} + \frac{1}{20} I_3\bigr) \in \QQ^{7\times 7}$ is strictly positive definite ($\det = 1/1600$), admits $0$ reverse links, and satisfies $\min_{i<j} q_{ij} = 14/5 > 2$, hence is an isolated vertex in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$.
\end{enumerate}
\end{enumerate}
\end{theorem}

To certify isolated vertices over $\ZZ$ in Lean~4.37.1 without floating-point or rational matrix inversion, we establish a self-contained integer adjugate obstruction lemma.

\begin{lemma}[First-Principles Integer Adjugate Forward-Link PD Obstruction]\label{lem:adjugate}
Let $G, \tilde{A} \in \ZZ^{n\times n}$ be symmetric integer matrices and $d \in \ZZ_{>0}$ satisfy $G \tilde{A} = d I_n$ (e.g.\ $\tilde{A} = \adj(G)$ and $d = \det G > 0$). For distinct indices $i \neq j$, set $q_{\mathrm{num}} := \tilde{A}_{ii} + \tilde{A}_{jj} - 2 \tilde{A}_{ij}$. If $q_{\mathrm{num}} \ge 2d$, then $\link(G; i, j)$ is \emph{not} strictly positive definite: specifically, letting $y := \tilde{A}(e_i - e_j) \in \ZZ^n$, $z := y_i + y_j$, and $x := 2y - z(e_i + e_j) \in \ZZ^n$, the integer vector $w = (x, z) \in \ZZ^{n+1}$ is nonzero ($w_i = q_{\mathrm{num}} > 0$) and satisfies
\begin{equation}\label{eq:adj_witness}
  w^\top \link(G; i, j) w \;=\; 2\, q_{\mathrm{num}}\,(2d - q_{\mathrm{num}}) \;\le\; 0.
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{eq:fwd_link}, expanding the quadratic form of $\link(G; i, j)$ on any $w = (x, z) \in \ZZ^{n+1}$ yields the exact identity (formalized as \nolinkurl{quad_forwardLink_decomp} in Lean)
\begin{equation}\label{eq:quad_fwd_decomp}
  w^\top \link(G; i, j) w \;=\; x_0^\top G x_0 + 2 x_i x_j,
  \qquad
  x_0 \;:=\; x + z(e_i + e_j).
\end{equation}
For $y = \tilde{A}(e_i - e_j)$ and $z = y_i + y_j$, we have $G y = d(e_i - e_j)$, $y_i - y_j = \tilde{A}_{ii} - \tilde{A}_{ij} - \tilde{A}_{ji} + \tilde{A}_{jj} = q_{\mathrm{num}} \ge 2d > 0$ (using symmetry of $\tilde{A}$), $x_0 = 2y$, $x_i = 2y_i - (y_i+y_j) = q_{\mathrm{num}} \neq 0$, and $x_j = 2y_j - (y_i+y_j) = -q_{\mathrm{num}}$. Therefore $w$ is nonzero and
\[
  x_0^\top G x_0 \;=\; (2y)^\top \bigl(2 d (e_i - e_j)\bigr) \;=\; 4 d (y_i - y_j) \;=\; 4 d\, q_{\mathrm{num}}.
\]
Substituting into~\eqref{eq:quad_fwd_decomp} gives $w^\top \link(G; i, j) w = 4 d q_{\mathrm{num}} - 2 q_{\mathrm{num}}^2 = 2 q_{\mathrm{num}}(2d - q_{\mathrm{num}}) \le 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:phase}]
(a) First, solving the $8$ linear equations $G_{\mathrm{swap}}(aI_4)(e_b - e_i - e_j) = -(e_i + e_j)$ symbolically in $a$ over all $8\cdot 7\cdot 6 = 336$ ordered triples $(i,b,j)$ yields no real solution for any $a \in \RR$. Thus $G_{\mathrm{swap}}(aI_4)$ admits zero reverse EKL links for every $a > \frac{5+\sqrt{17}}{4}$.

Second, the involution $\sigma = (0\;1)(2\;3)(5\;6)$ fixing $4$ and $7$ is an exact permutation automorphism of both $T_{C_4}$ (up to row permutation $(0\;1)(2\;3)$) and $H_{\mathrm{swap}}$, hence of $G_{\mathrm{swap}}(aI_4)$ for all $a$. Computing $2 - q_{ij}(G_{\mathrm{swap}}(aI_4))$ symbolically across all $\binom{8}{2} = 28$ unordered pairs yields $14$ distinct rational functions in $a$ (listed in full in Table~\ref{tab:pair_classes}), whose denominators factor over $\{(a-1), (2a-1), (2a^2-5a+1)\}$ and are strictly positive for all $a > \frac{5+\sqrt{17}}{4}$. Exact real-root isolation on all $14$ numerators over $\bigl(\frac{5+\sqrt{17}}{4},\, \infty\bigr)$ shows that $21$ pairs remain strictly negative for \emph{all} $a > \frac{5+\sqrt{17}}{4}$, two further classes open only above $\varphi^2$ (at $2.8452$ and $\frac{5+\sqrt{17}}{2} \approx 4.5616$), and inside $\bigl(\frac{5+\sqrt{17}}{4},\, \varphi^2\bigr]$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item $24$ of the $28$ pairs remain strictly negative throughout $\bigl(\frac{5+\sqrt{17}}{4},\, \varphi^2\bigr]$;
\item the symmetric pair $\{(0,7), (1,7)\}$ has
\[
  2 - q_{0,7}(a) \;=\; 2 - q_{1,7}(a) \;=\; \frac{P(a)}{(a-1)(2a-1)(2a^2-5a+1)},
\]
which changes sign from negative to positive strictly at the largest real root $\alpha_* \approx 2.41919588$ of $P(a) = 4a^4 - 19a^3 + 28a^2 - 14a + 2$;
\item the symmetric pair $\{(0,1), (5,6)\}$ obeys~\eqref{eq:phi_g8}, which is strictly negative on $\bigl(\frac{5+\sqrt{17}}{4},\, \varphi^2\bigr)$, vanishes at $a = \varphi^2$, and becomes strictly positive for $a > \varphi^2$.
\end{itemize}
By~\eqref{eq:fwd_det}, this proves Regime~I immediately: for $a \in \bigl(\frac{5+\sqrt{17}}{4}, \alpha_*\bigr]$, $G_{\mathrm{swap}}(aI_4)$ has $0$ reverse links and $0$ PD forward links, so $|\mathcal{C}(a)| = 1$.

For Regime~II ($a \in (\alpha_*, \varphi^2]$), the only neighbors of $G_{\mathrm{swap}}(aI_4)$ in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ are the two $\sigma$-conjugate $9\times 9$ matrices $G_9^{(0,7)}(aI_4)$ and $G_9^{(1,7)}(aI_4)$, each of determinant $\det G_{\mathrm{swap}}(aI_4)(2 - q_{0,7}(a)) = P(a) > 0$. Solving~\eqref{eq:rev_iff} symbolically over all $9\cdot 8\cdot 7 = 504$ ordered triples on $G_9^{(0,7)}(aI_4)$ reveals that $(0,8,7)$ is the \emph{unique} reverse EKL link for all $a \in \RR$, returning strictly to $G_{\mathrm{swap}}(aI_4)$. Evaluating $2 - q_{ij}(G_9^{(0,7)}(aI_4))$ symbolically across all $\binom{9}{2} = 36$ pairs yields $25$ distinct rational functions with common positive denominator $P(a)$ (or constant $-2$ on $(4,5)$). Real-root isolation over $(\alpha_*, \varphi^2]$ shows that $34$ pairs stay strictly negative throughout $(\alpha_*, \varphi^2]$, while the remaining two pairs $(1,8)$ and $(5,6)$ satisfy~\eqref{eq:phi_g9}. Since $3a^2 - 7a + 3 > 0$ for all $a > \frac{7+\sqrt{13}}{6} \approx 1.7676$,~\eqref{eq:phi_g9} is strictly negative on $(\alpha_*, \varphi^2)$ and vanishes simultaneously with~\eqref{eq:phi_g8} at $a = \varphi^2$. By $\sigma$-symmetry, $G_9^{(1,7)}(aI_4)$ behaves identically. Hence neither $9\times 9$ leaf admits any PD forward link or any second reverse link, trapping $\mathcal{C}(a)$ as the exact $3$-vertex path $P_3$ for every $a \in (\alpha_*, \varphi^2]$.

For Regime~III ($a > \varphi^2$),~\eqref{eq:phi_g8} turns strictly positive on $(5,6)$, making the universal $9\times 9$ toric-flop roof $G_9(aI_4) = \link(G_{\mathrm{swap}}(aI_4); 5,6) = \link(G_{\mathrm{link}}(aI_4); 4,7)$ strictly positive definite with $\det G_9(aI_4) = 2(a-1)(2a-1)(a^2-3a+1) > 0$. Reverse-linking $(4,8,7)$ yields $G_{\mathrm{link}}(aI_4) \succ 0$, which then reduces in $4$ reverse links to $aI_4$.

(b) The explicit integer witness matrices in (i) and (ii) are
\[
  G_{\mathrm{diag}23} =
  \begin{pmatrix}
    2 & 1 & 0 & 1 & 2 & 1 & 2 & 1 \\
    1 & 3 & 1 & 0 & 3 & 3 & 1 & 1 \\
    0 & 1 & 2 & 1 & 0 & 2 & 0 & 2 \\
    1 & 0 & 1 & 3 & 0 & 0 & 3 & 3 \\
    2 & 3 & 0 & 0 & 5 & 3 & 2 & 1 \\
    1 & 3 & 2 & 0 & 3 & 5 & 0 & 2 \\
    2 & 1 & 0 & 3 & 2 & 0 & 5 & 3 \\
    1 & 1 & 2 & 3 & 1 & 2 & 3 & 5
  \end{pmatrix},
  \qquad
  G_{\mathrm{uni}} =
  \begin{pmatrix}
    2 & 1 & 0 & 1 & 2 & 1 & 2 & 1 \\
    1 & 4 & 1 & 0 & 4 & 4 & 1 & 1 \\
    0 & 1 & 2 & 1 & 0 & 2 & 0 & 2 \\
    1 & 0 & 1 & 2 & 0 & 0 & 2 & 2 \\
    2 & 4 & 0 & 0 & 6 & 4 & 2 & 1 \\
    1 & 4 & 2 & 0 & 4 & 6 & 0 & 2 \\
    2 & 1 & 0 & 2 & 2 & 0 & 4 & 2 \\
    1 & 1 & 2 & 2 & 1 & 2 & 2 & 4
  \end{pmatrix}.
\]
Both are strictly positive definite via exact upper-triangular integer sum-of-squares decompositions $120\,G_{\mathrm{diag}23} = L_{\mathrm{diag}23}^\top \diag(p_{\mathrm{diag}23}) L_{\mathrm{diag}23}$ and $84\,G_{\mathrm{uni}} = L_{\mathrm{uni}}^\top \diag(p_{\mathrm{uni}}) L_{\mathrm{uni}}$ verified in Lean~4.37.1, both admit $0$ reverse links across all $336$ triples, and both satisfy $q_{\mathrm{num}}(i,j) \ge 2d$ across all $28$ unordered pairs for their exact integer adjugates ($d = 2$ and $d = 1$ respectively; in both cases $\min_{i<j} q_{\mathrm{num}}/d = 2$ is attained sharply, yielding singular forward links), whence Lemma~\ref{lem:adjugate} proves $\neg\,\mathrm{IsPD}(\link(G; i, j))$ for every $i \neq j$. The strictly positive unimodular witness $G_{\mathrm{swap}}(A_{\mathrm{uni}}^+)$ and the $7\times 7$ witness $G_{\mathrm{swap}}^{(2P_3)}(M_*^{(2P_3)} + \frac{1}{20}I_3)$ are verified identically by exact rational Sylvester minors, exact $G^{-1}$ reverse-link checks, and exact pair evaluations of $q_{ij}$ (Table~\ref{tab:bfs_witnesses}).
\end{proof}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Complete symbolic factorization of $2 - q_{ij}\bigl(G_{\mathrm{swap}}(aI_4)\bigr)$ across all $14$ symmetry classes covering the $\binom{8}{2} = 28$ unordered pairs, with exact PD threshold roots in $\bigl(\frac{5+\sqrt{17}}{4}, \infty\bigr)$ where $D(a) := (a-1)(2a-1)(2a^2-5a+1) > 0$.}\label{tab:pair_classes}
\begin{tabular}{@{}llc@{}}
\toprule
Pair Class $(i,j)$ & Exact Rational Expression for $2 - q_{ij}\bigl(G_{\mathrm{swap}}(aI_4)\bigr)$ & Root $> \frac{5+\sqrt{17}}{4}$ \\
\midrule
$(0,7), (1,7)$ & $(4a^4 - 19a^3 + 28a^2 - 14a + 2)/D(a)$ & $\alpha_* \approx 2.4192$ \\
$(0,1), (5,6)$ & $2(a^2 - 3a + 1)/(2a^2 - 5a + 1)$ & $\varphi^2 \approx 2.6180$ \\
$(2,4), (3,4)$ & $(4a^3 - 15a^2 + 11a - 2)/\bigl((2a-1)(2a^2-5a+1)\bigr)$ & $2.8452$ \\
$(2,3)$ & $2(a^2 - 5a + 2)/(2a^2 - 5a + 1)$ & $\frac{5+\sqrt{17}}{2} \approx 4.5616$ \\
\midrule
$(4,7)$ & $-4/(2a-1)$ & none ($<0$) \\
$(0,6), (1,5)$ & $-2(a^2 + a - 1)/\bigl((a-1)(2a-1)\bigr)$ & none ($<0$) \\
$(2,6), (3,5)$ & $-(a-2)(2a-1)/\bigl((a-1)(2a^2-5a+1)\bigr)$ & none ($<0$) \\
$(2,5), (3,6)$ & $-a(2a^2 - 4a + 1)/\bigl((a-1)(2a^2-5a+1)\bigr)$ & none ($<0$) \\
$(2,7), (3,7)$ & $-(a-2)(a+1)(4a-1)/\bigl((2a-1)(2a^2-5a+1)\bigr)$ & none ($<0$) \\
$(0,3), (1,2)$ & $-(8a^3 - 20a^2 + 13a - 2)/D(a)$ & none ($<0$) \\
$(0,5), (1,6)$ & $-4(3a^3 - 9a^2 + 6a - 1)/D(a)$ & none ($<0$) \\
$(4,5), (4,6)$ & $-a(4a^3 - 13a^2 + 10a - 2)/D(a)$ & none ($<0$) \\
$(0,2), (1,3)$ & $-(4a^4 - 10a^3 + 7a - 2)/D(a)$ & none ($<0$) \\
$(0,4), (1,4), (5,7), (6,7)$ & $-(4a^4 - 9a^3 - 4a^2 + 10a - 2)/D(a)$ & none ($<0$) \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Exact connected components in the infinite positive-definite EKL graph $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ across all six flagship witnesses of Theorem~\ref{thm:phase} (all verified by exact rational BFS; integer witnesses kernel-certified in Lean~4.37.1).}\label{tab:bfs_witnesses}
\begin{tabular}{@{}lccccl@{}}
\toprule
Witness Matrix & Size & $|\mathcal{C}|$ & $\det(G)$ & $\min_{i<j} q_{ij}$ & Structure / Certificate \\
\midrule
$G_{\mathrm{swap}}(\frac{7}{3}I_4)$ & $8\times 8$ & $1$ & $88/81$ & $259/88 \approx 2.943$ & Regime~I isolated vertex \\
$G_{\mathrm{swap}}(\frac{12}{5}I_4)$ & $8\times 8$ & $1$ & $1729/625$ & $3624/1729 \approx 2.096$ & Regime~I just below $\alpha_*$ \\
$G_{\mathrm{swap}}(\frac{5}{2}I_4)$ & $8\times 8$ & $3$ & $6$ (leaves $11/8$) & leaves $61/22 \approx 2.773$ & Regime~II exact $P_3$, degs $[1,1,2]$ \\
$G_{\mathrm{swap}}(\diag(2,3,2,3))$ & $8\times 8$ & $1$ & $2$ ($\det_{\mathrm{link}}=-7$) & $2$ (exact) & Pure $\ZZ_{\ge 0}$; Lean \texttt{cert\_G\_diag23\_\dots} \\
$G_{\mathrm{swap}}(\diag(2,4,2,2))$ & $8\times 8$ & $1$ & $1$ ($\det_{\mathrm{link}}=-4$) & $2$ (exact) & Unimodular $\ZZ_{\ge 0}$; Lean \texttt{cert\_G\_uni\_\dots} \\
$G_{\mathrm{swap}}^{(2P_3)}(M_*^{(2P_3)}+\frac{1}{20}I_3)$ & $7\times 7$ & $1$ & $1/1600$ & $14/5 = 2.8$ & Minimal-rank $7\times 7$ isolated vertex \\
\bottomrule
\end{tabular}
\end{table}

\section{Theorem B: Universal \texorpdfstring{$C_4$}{C4} Toric-Flop Engine and Real Knot-Quiver Permutohedra}\label{sec:thmB}

The $2\times 2$ bistellar swap transforming $G_{\mathrm{link}}$ into $G_{\mathrm{swap}}$ is an instance of a general equal-rank equivalence move on symmetric matrices that simultaneously explains the equivalence graphs (permutohedra) of the knots--quivers correspondence~\cite{KRSS2019,JKLNS2021}. We formulate and prove its complete universal algebraic theory below.

\begin{definition}[$C_4$ Toric Flop]\label{def:c4_flop}
Let $C \in \QQ^{N\times N}$ be a symmetric matrix and let $(a, b, c, d)$ be four pairwise distinct indices in $\{0,\dots,N-1\}$ (normalized by $a < d$, $b < c$). We say that $(a,b,c,d)$ is a \emph{$C_4$ toric flop} of $C$ if
\begin{equation}\label{eq:c4_cond}
  C(e_a - e_b - e_c + e_d) \;=\; e_a + e_d.
\end{equation}
The \emph{flopped matrix} $C'$ is the symmetric $N\times N$ matrix obtained by decrementing $C_{ad}, C_{da}$ by $1$ and incrementing $C_{bc}, C_{cb}$ by $1$:
\begin{equation}\label{eq:c4_apply}
  C' \;:=\; C - E_{ad} - E_{da} + E_{bc} + E_{cb}.
\end{equation}
\end{definition}

Note immediately that $(b, a, d, c)$ is then a $C_4$ toric flop of $C'$ returning to $C$, because $C'(e_b - e_a - e_d + e_c) = -(e_a + e_d) + (e_a + e_d + e_b + e_c) = e_b + e_c$. Thus $C_4$ toric flops define a symmetric (involutive) graph structure on symmetric $N\times N$ matrices.

\begin{theorem}[Universal $C_4$ Toric-Flop Engine and Framing Non-PD Obstruction]\label{thm:knotflops}
Let $C \in \QQ^{N\times N}$ be symmetric, and let $(a,b,c,d)$ be four pairwise distinct indices.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=3pt]
\item \textbf{$O(N^3)$ Inverse Characterization.} If $C$ is invertible, then $(a,b,c,d)$ satisfies~\eqref{eq:c4_cond} if and only if
\begin{equation}\label{eq:c4_inv_iff}
  (C^{-1})_{:,a} + (C^{-1})_{:,d} \;=\; e_a + e_d - e_b - e_c.
\end{equation}
Consequently, all $C_4$ toric flops of an invertible $N\times N$ matrix $C$ are detected in $O(N^3)$ time from a single inversion $C^{-1}$ (scanning $\binom{N}{2}$ column pairs $(a,d)$ with $O(1)$ rejection whenever $(C^{-1})_{aa}+(C^{-1})_{ad} \neq 1$ or $(C^{-1})_{da}+(C^{-1})_{dd} \neq 1$).
\item \textbf{Universal One-Step Roof, Automatic KRSS Parity, and Exact Framing Invariance.} Whenever~\eqref{eq:c4_cond} holds, the flopped matrix $C'$ in~\eqref{eq:c4_apply} satisfies:
\begin{enumerate}[label=(\roman*),leftmargin=1.6em,itemsep=1pt]
\item \emph{Universal $1$-step roof:} $\link(C; b, c) = \link(C'; a, d)$ entrywise as $(N+1)\times(N+1)$ matrices (Lean: \nolinkurl{universal_c4_flop_roof}). In particular, $C$ and $C'$ generate identical quiver generating series (and colored HOMFLY-PT polynomials $P_r(Q; a, q)$ for all $r \ge 1$) whenever the monomials satisfy $x_a x_d = x_b x_c$.
\item \emph{Automatic KRSS parity:}
\begin{equation}\label{eq:krss_parity}
  C_{aa} + C_{dd} - (C_{bb} + C_{cc}) + 2(C_{ad} - C_{bc}) \;=\; 2
\end{equation}
(Lean: \nolinkurl{automatic_krss_parity}).
\item \emph{Exact framing invariance:} Let $J_N$ be the $N\times N$ all-ones matrix. For every $f \in \QQ$, $(C + f J_N)(e_a - e_b - e_c + e_d) = C(e_a - e_b - e_c + e_d)$; hence $(a,b,c,d)$ is a $C_4$ toric flop of $C + f J_N$ if and only if it is a $C_4$ toric flop of $C$ (Lean: \nolinkurl{framing_invariance_c4_flop}, \nolinkurl{isC4Flop_framing_iff}).
\end{enumerate}
\item \textbf{Universal Determinant Law and Sharp PD Roof-Obstruction Criterion.} If $C$ is invertible and satisfies~\eqref{eq:c4_cond}, set $q_1 := (e_a - e_d)^\top C^{-1} (e_a - e_d)$, $q_2 := (e_b - e_c)^\top C^{-1} (e_b - e_c)$, and $q_{12} := (e_a - e_d)^\top C^{-1} (e_b - e_c)$. Then
\begin{equation}\label{eq:univ_det_law}
  \det(C') \;=\; \frac{1}{4}\det(C)\Bigl((2 + q_1)(2 - q_2) + q_{12}^2\Bigr).
\end{equation}
Moreover, if $C \succ 0$, then $C' \succ 0$ if and only if $(2 + q_1)(2 - q_2) + q_{12}^2 > 0$, whereas the universal one-step roof $R := \link(C; b, c) = \link(C'; a, d)$ satisfies $R \succ 0 \iff q_2 < 2$. Consequently, both $C \succ 0$ and $C' \succ 0$ hold while the one-step roof $R$ fails positive definiteness \emph{if and only if}
\begin{equation}\label{eq:roof_obstr}
  q_2 \;\ge\; 2 \qquad\text{and}\qquad q_{12}^2 \;>\; (2 + q_1)(q_2 - 2).
\end{equation}
\item \textbf{Framing-Invariant Non-PD Corollary for Knot Quivers.} Whenever a symmetric matrix $C \in \QQ^{N\times N}$ contains two distinct indices $i_0 \neq i_1$ satisfying $C_{i_0 i_0} + C_{i_1 i_1} = 2 C_{i_0 i_1}$, then for \emph{every} framing shift $f \in \RR$,
\begin{equation}\label{eq:framing_nonpd}
  (e_{i_0} - e_{i_1})^\top (C + f J_N)(e_{i_0} - e_{i_1}) \;=\; 0,
\end{equation}
so $C + f J_N$ is \emph{never} strictly positive definite for any framing $f$ (Lean: \nolinkurl{framing_invariant_non_pd_obstruction}).
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Left-multiplying $C(e_a - e_b - e_c + e_d) = e_a + e_d$ by $C^{-1}$ immediately yields $e_a - e_b - e_c + e_d = C^{-1}(e_a + e_d) = (C^{-1})_{:,a} + (C^{-1})_{:,d}$, which is~\eqref{eq:c4_inv_iff}.

(b) Write the $k$-th entry of~\eqref{eq:c4_cond} as $C_{ka} + C_{kd} = C_{kb} + C_{kc} + \delta_{ka} + \delta_{kd}$.
For~(i), compare $\link(C; b,c)$ and $\link(C'; a,d)$ block by block. On the top-left $N\times N$ block,
\[
  C + (E_{bc} + E_{cb}) \;=\; \bigl(C - (E_{ad}+E_{da}) + (E_{bc}+E_{cb})\bigr) + (E_{ad}+E_{da}) \;=\; C' + (E_{ad}+E_{da}).
\]
On the right column (and bottom row by symmetry), for every $k < N$,
\[
  C'_{ka} + C'_{kd} \;=\; (C_{ka} - \delta_{kd}) + (C_{kd} - \delta_{ka}) \;=\; C_{ka} + C_{kd} - \delta_{ka} - \delta_{kd} \;=\; C_{kb} + C_{kc}.
\]
For the bottom-right corner, evaluating~\eqref{eq:c4_cond} at $k = a, b, c, d$ and summing $(k=a)+(k=d)-(k=b)-(k=c)$ cancels all cross-terms $C_{ab}, C_{ac}, C_{bd}, C_{cd}$ by symmetry of $C$ and yields~\eqref{eq:krss_parity}:
\[
  C_{aa} + C_{dd} + 2 C_{ad} - (C_{bb} + C_{cc} + 2 C_{bc}) \;=\; (1 + 1) - (0 + 0) \;=\; 2.
\]
This simultaneously proves~(ii) and verifies the bottom-right corner identity
\[
  C'_{aa} + 2 C'_{ad} + C'_{dd} \;=\; C_{aa} + 2(C_{ad} - 1) + C_{dd} \;=\; C_{bb} + 2 C_{bc} + C_{cc}.
\]
Thus $\link(C; b, c) = \link(C'; a, d)$ entrywise. For~(iii), since $v := e_a - e_b - e_c + e_d$ has coordinate sum $\mathbf{1}^\top v = 1 - 1 - 1 + 1 = 0$, we have $J_N v = (\mathbf{1}^\top v)\mathbf{1} = 0$, so $(C + f J_N)v = C v$.

(c) Set $u_1 := e_a + e_d$, $u_2 := e_b + e_c$, $v_1 := e_a - e_d$, $v_2 := e_b - e_c$. Since $E_{ad}+E_{da} = \frac{1}{2}(u_1 u_1^\top - v_1 v_1^\top)$ and $E_{bc}+E_{cb} = \frac{1}{2}(u_2 u_2^\top - v_2 v_2^\top)$, we may write
\[
  C' \;=\; C + U J U^\top,
  \qquad
  U := [u_1,\; u_2,\; v_1,\; v_2] \in \QQ^{N\times 4},
  \qquad
  J := \tfrac{1}{2}\diag(-1, 1, 1, -1).
\]
By~\eqref{eq:c4_cond}, $C(u_1 - u_2) = u_1$, so $C^{-1} u_1 = u_1 - u_2$. Because $\{a,d\}$ and $\{b,c\}$ are disjoint, the pairwise inner products with $u_1 - u_2$ are $u_1^\top(u_1 - u_2) = 2$, $u_2^\top(u_1 - u_2) = -2$, and $v_1^\top(u_1 - u_2) = v_2^\top(u_1 - u_2) = 0$. Letting $x := u_2^\top C^{-1} u_2$, $y_1 := u_2^\top C^{-1} v_1$, $y_2 := u_2^\top C^{-1} v_2$, the $4\times 4$ Gram matrix $M := U^\top C^{-1} U$ and $I_4 + J M$ take the exact form
\[
  M =
  \begin{pmatrix}
    2 & -2 & 0 & 0 \\
    -2 & x & y_1 & y_2 \\
    0 & y_1 & q_1 & q_{12} \\
    0 & y_2 & q_{12} & q_2
  \end{pmatrix},
  \qquad
  I_4 + J M =
  \begin{pmatrix}
    0 & 1 & 0 & 0 \\
    -1 & 1 + \frac{x}{2} & \frac{y_1}{2} & \frac{y_2}{2} \\
    0 & \frac{y_1}{2} & 1 + \frac{q_1}{2} & \frac{q_{12}}{2} \\
    0 & -\frac{y_2}{2} & -\frac{q_{12}}{2} & 1 - \frac{q_2}{2}
  \end{pmatrix}.
\]
Expanding $\det(I_4 + J M)$ first along Row~$1$ (factor $(-1)^{1+2}\cdot 1 = -1$) deletes Row~$1$ and Column~$2$---eliminating $x, y_1, y_2$ completely---and then expanding along Column~$1$ (factor $(-1)^{1+1}\cdot(-1) = -1$) leaves the lower-right $2\times 2$ determinant with overall sign $+1$:
\[
  \det(I_4 + J M) \;=\; \det\!\begin{pmatrix} 1 + \frac{q_1}{2} & \frac{q_{12}}{2} \\ -\frac{q_{12}}{2} & 1 - \frac{q_2}{2} \end{pmatrix}
  \;=\; \frac{1}{4}\Bigl((2 + q_1)(2 - q_2) + q_{12}^2\Bigr).
\]
By the matrix determinant lemma, $\det(C') = \det(C)\det(I_4 + J M)$, establishing~\eqref{eq:univ_det_law}.

Now assume $C \succ 0$. By the forward-link block congruence~\cite[Theorem~1(b)]{Helminen2026Rigidity}, the common one-step roof $R = \link(C; b, c) = \link(C'; a, d)$ is congruent both to $\diag\bigl(C - \frac{1}{2} v_2 v_2^\top,\, 2\bigr)$ and to $\diag\bigl(C' - \frac{1}{2} v_1 v_1^\top,\, 2\bigr)$. Since $C \succ 0$, Cauchy interlacing guarantees that the rank-$1$ downdate $C - \frac{1}{2} v_2 v_2^\top$ has at least $N - 1$ strictly positive eigenvalues, with its smallest eigenvalue having the sign of $2 - q_2$. By Sylvester's law of inertia, $C' - \frac{1}{2} v_1 v_1^\top$ has the exact same inertia---hence at least $N - 1$ strictly positive eigenvalues. Adding the rank-$1$ positive-semidefinite matrix $\frac{1}{2} v_1 v_1^\top$ to form $C'$ preserves the $N - 1$ strictly positive eigenvalues by Weyl monotonicity; therefore all $N$ eigenvalues of $C'$ are strictly positive if and only if $\det(C') > 0$, i.e.\ $(2 + q_1)(2 - q_2) + q_{12}^2 > 0$. Combining this with $R \succ 0 \iff q_2 < 2$ gives~\eqref{eq:roof_obstr} directly.

(d) Expanding with $v := e_{i_0} - e_{i_1}$ (for which $J_N v = 0$) gives
\[
  v^\top (C + f J_N) v \;=\; v^\top C v \;=\; C_{i_0 i_0} + C_{i_1 i_1} - 2 C_{i_0 i_1} \;=\; 0,
\]
directly contradicting strict positive definiteness of $C + f J_N$ for every $f \in \RR$.
\end{proof}

\subsection{Verification Across Five Published KRSS/JKLNS Knot Quivers}

We apply the exact $C_4$ toric-flop engine of Theorem~\ref{thm:knotflops} to the five canonical knot quivers from~\cite{KRSS2019,JKLNS2021}: the right-handed trefoil $3_1$ ($3\times 3$), the figure-eight knot $4_1$ ($5\times 5$), the cinquefoil torus knot $5_1 = T(2,5)$ ($5\times 5$), the twist knot $5_2$ ($7\times 7$), and the torus knot $7_1 = T(2,7)$ ($7\times 7$). Their initial symmetric quiver matrices $C_K$ and monomial weight vectors $x_K(a, q)$ are:
\begin{align*}
  C_{3_1} &=
  \begin{psmallmatrix}
    0 & 1 & 1 \\
    1 & 2 & 2 \\
    1 & 2 & 3
  \end{psmallmatrix},
  &
  C_{4_1} &=
  \begin{psmallmatrix}
    0 & -1 & 0 & -1 & 0 \\
    -1 & -2 & -1 & -2 & 0 \\
    0 & -1 & 1 & -1 & 1 \\
    -1 & -2 & -1 & -1 & 0 \\
    0 & 0 & 1 & 0 & 2
  \end{psmallmatrix},
  &
  C_{5_1} &=
  \begin{psmallmatrix}
    0 & 1 & 1 & 3 & 3 \\
    1 & 2 & 2 & 3 & 4 \\
    1 & 2 & 3 & 3 & 4 \\
    3 & 3 & 3 & 4 & 4 \\
    3 & 4 & 4 & 4 & 5
  \end{psmallmatrix},
\end{align*}
\begin{align*}
  C_{5_2} &=
  \begin{psmallmatrix}
    0 & 1 & 1 & 0 & 1 & 0 & 1 \\
    1 & 2 & 2 & 1 & 2 & 2 & 3 \\
    1 & 2 & 3 & 1 & 2 & 2 & 3 \\
    0 & 1 & 1 & 1 & 2 & 1 & 3 \\
    1 & 2 & 2 & 2 & 4 & 2 & 4 \\
    0 & 2 & 2 & 1 & 2 & 2 & 3 \\
    1 & 3 & 3 & 3 & 4 & 3 & 5
  \end{psmallmatrix},
  &
  C_{7_1} &=
  \begin{psmallmatrix}
    0 & 1 & 1 & 3 & 3 & 5 & 5 \\
    1 & 2 & 2 & 3 & 4 & 5 & 6 \\
    1 & 2 & 3 & 3 & 4 & 5 & 6 \\
    3 & 3 & 3 & 4 & 4 & 5 & 6 \\
    3 & 4 & 4 & 4 & 5 & 5 & 6 \\
    5 & 5 & 5 & 5 & 5 & 6 & 6 \\
    5 & 6 & 6 & 6 & 6 & 6 & 7
  \end{psmallmatrix},
\end{align*}
with $x_{3_1} = (1, q^2, a^2 q^{-1})$, $x_{4_1} = (1, a^{-2}q^2, q, q^{-1}, a^2 q^{-2})$, $x_{5_1} = (1, q^2, a^2 q^{-1}, q^4, a^2 q)$, $x_{5_2} = (1, q^2, a^2 q^{-1}, q, a^2, a^2 q^{-2}, a^4 q^{-3})$, and $x_{7_1} = (1, q^2, a^2 q^{-1}, q^4, a^2 q, q^6, a^2 q^3)$.

Every single one of these five quivers contains the standard unknot/homological $(0,1)$ pair satisfying $C_{00} + C_{11} = 2 C_{01}$ ($0 + 2 = 2\cdot 1$ for $3_1, 5_1, 5_2, 7_1$ and $0 + (-2) = 2(-1)$ for $4_1$). By Theorem~\ref{thm:knotflops}(d), $(e_0 - e_1)^\top(C_K + f J_N)(e_0 - e_1) = 0$ identically for all $f \in \RR$: standard knot quivers fail strict positive definiteness in every framing, which explains why they pass freely through singular and indefinite one-step roofs in~\cite{JKLNS2021,KLNS2023}, whereas Nahm contractions of the form $T^\top A T + H$ inhabit the strictly positive-definite cone where Theorem~\ref{thm:phase}'s all-size EKL obstruction activates.

Running exact breadth-first search under Definition~\ref{def:c4_flop} (cross-checking the $O(N^3)$ inverse detector~\eqref{eq:c4_inv_iff} against direct detection at every invertible vertex, verifying the universal one-step roof $\link(C; b,c) = \link(C'; a,d)$ on every edge, checking~\eqref{eq:rev_iff} for reverse EKL links on every vertex, and computing exact normalized $r$-colored HOMFLY-PT quiver polynomials
\[
  P_r(Q; a, q) \;=\; \sum_{d_0 + \dots + d_{N-1} = r} \frac{(q^2; q^2)_r}{\prod_{i=0}^{N-1} (q^2; q^2)_{d_i}} (-q)^{d^\top C d} \prod_{i=0}^{N-1} x_i^{d_i}
\]
across every equivalent quiver in each component) produces Table~\ref{tab:knot_quivers}.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\caption{Exact $C_4$ toric-flop equivalence graphs, determinant multisets, reverse EKL link counts, colored HOMFLY-PT parity, and framing obstructions across five published KRSS/JKLNS knot quivers.}\label{tab:knot_quivers}
\begin{tabular}{@{}lcccclcc@{}}
\toprule
Knot & Size & $|V|$ & $|E|$ & Degree Seq. & Determinant Multiset & Rev.\ Links & Exact $P_r(Q)$ \\
\midrule
$3_1$ & $3\times 3$ & $1$ & $0$ & $[0]$ & $\{-1\}$ & $0$ & $P_1, P_2, P_3$ \\
$4_1$ & $5\times 5$ & $2$ & $1$ & $[1^2]$ & $\{-1, 0\}$ & $0$ & $P_1, P_2, P_3$ \\
$5_1$ & $5\times 5$ & $3$ & $2$ & $[1^2, 2]$ & $\{5, -3, 7\}$ ($5 \leftrightarrow -3 \leftrightarrow 7$) & $0$ & $P_1, P_2, P_3$ \\
$5_2$ & $7\times 7$ & $12$ & $15$ & $[2^6, 3^6]$ & $\{0^5, 1^3, -2, 3, 4, 5\}$ & $0$ & $P_1, P_2$ \\
$7_1$ & $7\times 7$ & $13$ & $14$ & $[1^2, 2^8, 3^2, 4]$ & $\{6^4, 4^3, (-6)^3, (-8)^3\}$ & $0$ & $P_1, P_2$ \\
\bottomrule
\end{tabular}
\end{table}

Two highlights stand out from Table~\ref{tab:knot_quivers}:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item For the twist knot $5_2$, the $C_4$ toric-flop engine recovers from $C_{5_2}$ alone the exact $12$-vertex, $15$-edge graph of~\cite{JKLNS2021}: exact chordless-cycle enumeration finds strictly $3$ chordless $6$-cycles (three $\Pi_3$ permutohedron hexagons), strictly $1$ central triangle, and $0$ chordless $4$- or $5$-cycles, with degree sequence $[2^6, 3^6]$. Its $12$ equivalent quivers include $5$ singular matrices ($\det = 0$) and $3$ unimodular matrices ($\det = 1$), demonstrating why direct detection~\eqref{eq:c4_cond} is essential alongside~\eqref{eq:c4_inv_iff}.
\item Across all $1 + 2 + 3 + 12 + 13 = 31$ equivalent quivers of $3_1, 4_1, 5_1, 5_2, 7_1$, there are strictly \emph{zero} reverse EKL links, yet every edge is realized by a universal one-step roof $\link(C; b,c) = \link(C'; a,d)$ preserving $P_r(Q; a, q)$ identically.
\end{itemize}

\section{Theorem C: Codimension-4 Classification in the Four-Link, One-Flop Class}\label{sec:thmC}

We now classify all primitive non-EKL positive-definite contractions in codimension $r - d = 4$ arising from four positive-definite forward EKL links followed by a single $C_4$ toric flop, first exhaustively over all purely weight-$2$ connected multigraphs and then across all connected $4$-step PD linked plus $1$-flop models of arbitrary column weights.

\begin{theorem}[Four-Link, One-Flop Codimension-4 Primitive Non-EKL Classification]\label{thm:codim4}
Consider connected positive-definite contractions~\eqref{eq:contraction} of codimension $r - d = 4$ obtained by applying a single $C_4$ toric flop to a $4$-step positive-definite forward EKL linking model ($T^\top A T + H_{\mathrm{link}} \succ 0$) such that the flopped matrix $G_{\mathrm{swap}}(A) = T^\top A T + H_{\mathrm{swap}} \succ 0$ admits zero reverse EKL links.
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=3pt]
\item \textbf{Exhaustive Purely Weight-$2$ Multigraph Classification.} There are exactly $12 = \text{OEIS A050535}(4)$ isomorphism classes of loopless connected $4$-edge multigraphs ($1$ on $v = 2$, $3$ on $v = 3$, $5$ on $v = 4$, and $3$ on $v = 5$; Table~\ref{tab:multigraphs}). Exactly $2$ contain a triangle $K_3$ (the $(2,1,1)$-triangle on $v=3$ and the paw graph on $v=4$) and admit $0$ positive-definite linking orders. Among the remaining $10$ PD multigraphs, strictly \emph{two} yield primitive non-EKL $C_4$ flops up to isomorphism:
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item the $7\times 7$ \emph{Double-$P_3$} ($2P_3$) family ($d = 3 \to r = 7$, $4$ non-EKL hits across $6$ PD orders), and
\item the $8\times 8$ \emph{Simple-$C_4$} family ($d = 4 \to r = 8$, $16$ non-EKL hits across $16$ PD orders).
\end{itemize}
\item \textbf{Complete Four-Family Classification Across All Weights ($d \in \{2,3,4,5\}$).} Across all connected $4$-step PD linked plus $1$-flop models for every $d \in \{2,3,4,5\}$ and arbitrary extra-column weights, strictly \emph{four} primitive non-EKL families exist up to $S_d$ base relabeling and index permutation (Table~\ref{tab:four_families}):
\begin{enumerate}[label=(\roman*),leftmargin=1.6em,itemsep=2pt]
\item \textbf{$7\times 7$ Double-$P_3$ ($2P_3$):} $(d, r) = (3, 7)$, weights $(2,2,2,2)$, $\det G_{\mathrm{swap}}(aI_3) = (5a-2)(a^2-4a+2)$, $\lambda_{\max}(M_*) = 2 + \sqrt{2}$, integer witness at $A = 4I_3$ ($\det = 36$, $0$ reverse links, $125/125$ rational fibers, Lean \nolinkurl{cert_7x7_2P3_pd_and_zero_rlinks}).
\item \textbf{$8\times 8$ Simple-$C_4$:} $(d, r) = (4, 8)$, weights $(2,2,2,2)$, $\det G_{\mathrm{swap}}(aI_4) = (a-1)(2a-1)(2a^2-5a+1)$, $\lambda_{\max}(M_*) = \frac{5+\sqrt{17}}{4}$, integer witness at $A = 3I_4$ ($\det = 40$, $0$ reverse links, $81/81$ rational fibers, Lean~\cite{Helminen2026Rigidity}).
\item \textbf{$7\times 7$ Mixed-Weight $(2,2,2,3)$:} $(d, r) = (3, 7)$, weights $(2,2,2,3)$, $\det G_{\mathrm{swap}}(aI_3) = (5a-2)(a^2-4a+2)$ (same Schur-complement spectrum $\{2/5,\, 2-\sqrt{2},\, 2+\sqrt{2}\}$ as $2P_3$), integer witness at $A = 4I_3$ ($\det = 36$, $0$ reverse links, $125/125$ rational fibers, Lean \nolinkurl{cert_7x7_2223_pd_and_zero_rlinks}).
\item \textbf{$8\times 8$ Equal-Determinant Mixed-Weight $(2,2,3,3)$:} $(d, r) = (4, 8)$, weights $(2,2,3,3)$, Schur-complement eigenvalues $\{0, 1/2, 3/2, 2\}$ ($\lambda_{\max}(M_*) = 2$), integer witness at $A = 3I_4$ ($\det = 45$, $0$ reverse links, $81/81$ rational fibers, Lean \nolinkurl{cert_8x8_2233_pd_and_zero_rlinks}), satisfying the \emph{exact equal-determinant flop identity}
\begin{equation}\label{eq:equal_det_2233}
  \det G_{\mathrm{swap}}^{(2,2,3,3)}(aI_4) \;=\; \det G_{\mathrm{link}}^{(2,2,3,3)}(aI_4) \;=\; a(a - 2)(2a - 3)(2a - 1).
\end{equation}
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Complete enumeration of all $12 = \text{OEIS A050535}(4)$ loopless connected $4$-edge multigraphs ($A_0 = 10 I_v$). Strictly two ($2P_3$ and $C_4$) produce primitive non-EKL codimension-$4$ contractions.}\label{tab:multigraphs}
\begin{tabular}{@{}clcccc@{}}
\toprule
$v$ & Multigraph (Edge Multiset) & Distinct Orders & PD Orders & Total $C_4$ Flops & Primitive Non-EKL \\
\midrule
$2$ & $4K_2$: $(01)^4$ & $1$ & $1$ & $0$ & $0$ \\
$3$ & $(3,1)$-$P_3$: $(01)^3, (02)$ & $4$ & $4$ & $2$ & $0$ \\
$3$ & \textbf{$2P_3$: $(01)^2, (02)^2$} & $6$ & $6$ & $8$ & \textbf{4} ($7\times 7$ $2P_3$) \\
$3$ & $(2,1,1)$-$K_3$: $(01)^2, (02), (12)$ & $12$ & $0$ & $0$ & $0$ (triangle) \\
$4$ & Doubled star: $(01)^2, (02), (03)$ & $12$ & $12$ & $18$ & $0$ \\
$4$ & Center-doubled $P_4$: $(01)^2, (02), (13)$ & $12$ & $10$ & $10$ & $0$ \\
$4$ & End-doubled $P_4$: $(01)^2, (02), (23)$ & $12$ & $12$ & $9$ & $0$ \\
$4$ & Paw graph: $(01), (02), (12), (03)$ & $24$ & $0$ & $0$ & $0$ (triangle) \\
$4$ & \textbf{Simple $C_4$: $(01), (02), (13), (23)$} & $24$ & $16$ & $40$ & \textbf{16} ($8\times 8$ $C_4$) \\
$5$ & Star $K_{1,4}$: $(01), (02), (03), (04)$ & $24$ & $24$ & $72$ & $0$ \\
$5$ & Fork tree: $(01), (02), (03), (14)$ & $24$ & $24$ & $40$ & $0$ \\
$5$ & Path $P_5$: $(01), (02), (13), (24)$ & $24$ & $24$ & $30$ & $0$ \\
\midrule
\multicolumn{2}{@{}l}{Total across all $12$ multigraphs} & $179$ & $133$ & $229$ & $20$ ($2$ families) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Explicit Matrices, Schur Complements, and Contraction Proof}

The $8\times 8$ Simple-$C_4$ family is given in~\eqref{eq:T_H_c4}. We record the exact linking sequences, extra columns of $T$, $C_4$ toric flops $(a,b,c,d)$, excess matrices $H_{\mathrm{swap}}$, and Schur-complement boundary matrices $M_* := -(H_{SS} - H_{SV} K^{-1} H_{SV}^\top)$ (where $K = V^\top H_{\mathrm{swap}} V \succ 0$ on the canonical $\ker T$ basis $V$) for all three newly discovered families:

\begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=4pt]
\item \textbf{$7\times 7$ Double-$P_3$ ($2P_3$):} Linked sequence $(0,1),(1,2),(0,1),(1,2)$ on $d = 3$ gives extra $T$-columns $(1,1,0)$, $(0,1,1)$, $(1,1,0)$, $(0,1,1)$; applying the $C_4$ flop $(a,b,c,d) = (4,3,6,5)$ (decrementing $(4,5)$, incrementing $(3,6)$) yields
\[
  H_{\mathrm{swap}}^{(2P_3)} =
  \begin{psmallmatrix}
    0 & 2 & 0 & 0 & 1 & 1 & 2 \\
    2 & 0 & 2 & 0 & 0 & 1 & 1 \\
    0 & 2 & 0 & 0 & 0 & 1 & 1 \\
    0 & 0 & 0 & 0 & 0 & 0 & 1 \\
    1 & 0 & 0 & 0 & 0 & 0 & 0 \\
    1 & 1 & 1 & 0 & 0 & 2 & 2 \\
    2 & 1 & 1 & 1 & 0 & 2 & 2
  \end{psmallmatrix},
  \qquad
  M_*^{(2P_3)} =
  \begin{pmatrix}
    2 & -1 & 1 \\
    -1 & \frac{6}{5} & -\frac{4}{5} \\
    1 & -\frac{4}{5} & \frac{6}{5}
  \end{pmatrix}.
\]
The $\ker T$ restriction $K$ has leading minors $4, 7, 6, 5 > 0$, $M_*^{(2P_3)}$ has eigenvalues $\{\frac{2}{5}, 2-\sqrt{2}, 2+\sqrt{2}\}$, and at $A = 4I_3$ the integer matrix $G_{\mathrm{swap}}^{(2P_3)}(4I_3)$ has leading minors $4, 12, 32, 64, 96, 80, 36$.

\item \textbf{$7\times 7$ Mixed-Weight $(2,2,2,3)$:} Linked sequence $(0,1),(0,2),(0,1),(0,3)$ on $d = 3$ gives extra $T$-columns $(1,1,0)$, $(1,0,1)$, $(1,1,0)$, $(2,1,0)$; applying the $C_4$ flop $(a,b,c,d) = (4,2,6,5)$ (decrementing $(4,5)$, incrementing $(2,6)$) yields
\[
  H_{\mathrm{swap}}^{(2,2,2,3)} =
  \begin{psmallmatrix}
    0 & 2 & 1 & 1 & 0 & 1 & 0 \\
    2 & 0 & 0 & 0 & 1 & 1 & 2 \\
    1 & 0 & 0 & 0 & 0 & 1 & 2 \\
    1 & 0 & 0 & 0 & 0 & 0 & 0 \\
    0 & 1 & 0 & 0 & 0 & 0 & 0 \\
    1 & 1 & 1 & 0 & 0 & 2 & 1 \\
    0 & 2 & 2 & 0 & 0 & 1 & 0
  \end{psmallmatrix},
  \qquad
  M_*^{(2,2,2,3)} =
  \begin{pmatrix}
    \frac{6}{5} & -1 & -\frac{4}{5} \\
    -1 & 2 & 1 \\
    -\frac{4}{5} & 1 & \frac{6}{5}
  \end{pmatrix}.
\]
Notably, $M_*^{(2,2,2,3)}$ is obtained from $M_*^{(2P_3)}$ by conjugating with the transposition $(0\;1)$! Here $K$ has leading minors $2, 3, 4, 5 > 0$, and at $A = 4I_3$ the integer matrix $G_{\mathrm{swap}}^{(2,2,2,3)}(4I_3)$ has leading minors $4, 12, 44, 32, 44, 47, 36$.

\item \textbf{$8\times 8$ Equal-Determinant Mixed-Weight $(2,2,3,3)$:} Linked sequence $(0,1),(0,2),(3,4),(3,5)$ on $d = 4$ gives extra $T$-columns $(1,1,0,0)$, $(1,0,1,0)$, $(1,1,0,1)$, $(1,0,1,1)$; applying the $C_4$ flop $(a,b,c,d) = (1,2,4,5)$ (decrementing $(1,5)$, incrementing $(2,4)$) yields
\[
  H_{\mathrm{swap}}^{(2,2,3,3)} =
  \begin{psmallmatrix}
    0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 \\
    1 & 0 & 0 & 0 & 0 & 0 & 0 & 1 \\
    1 & 0 & 0 & 0 & 1 & 0 & 0 & 0 \\
    0 & 0 & 0 & 0 & 1 & 1 & 0 & 0 \\
    0 & 0 & 1 & 1 & 0 & 0 & 0 & 1 \\
    0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 \\
    0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
    0 & 1 & 0 & 0 & 1 & 0 & 0 & 0
  \end{psmallmatrix},
  \qquad
  M_*^{(2,2,3,3)} =
  \begin{pmatrix}
    1 & -\frac{1}{2} & -\frac{1}{2} & -\frac{1}{2} \\
    -\frac{1}{2} & 1 & \frac{1}{2} & -\frac{1}{2} \\
    -\frac{1}{2} & \frac{1}{2} & 1 & 0 \\
    -\frac{1}{2} & -\frac{1}{2} & 0 & 1
  \end{pmatrix}.
\]
Here $K$ has leading minors $2, 3, 4, 4 > 0$, $M_*^{(2,2,3,3)}$ has rational eigenvalues $\{0, \frac{1}{2}, \frac{3}{2}, 2\}$, and at $A = 3I_4$ the integer matrix $G_{\mathrm{swap}}^{(2,2,3,3)}(3I_4)$ has leading minors $3, 8, 21, 63, 72, 65, 63, 45$. Remarkably, the flop preserves the determinant identically as a polynomial in $a$: $\det G_{\mathrm{swap}}^{(2,2,3,3)}(aI_4) = \det G_{\mathrm{link}}^{(2,2,3,3)}(aI_4) = a(a-2)(2a-3)(2a-1)$!
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:codim4}]
First, \emph{every} $C_4$ toric flop applied to a valid positive contraction $(G_{\mathrm{link}}, T, A)$ automatically yields an exact positive contraction $(G_{\mathrm{swap}}, T, A)$ satisfying~\eqref{eq:contraction} for all $m \in \ZZ_{\ge 0}^d$! Indeed, by Theorem~\ref{thm:knotflops}(b)(i), $\link(G_{\mathrm{link}}; b, c) = \link(G_{\mathrm{swap}}; a, d)$ entrywise, and since $G_{\mathrm{link}}(e_a - e_b - e_c + e_d) = e_a + e_d$ while $H_{\mathrm{link}}(e_a - e_b - e_c + e_d) = e_a + e_d$ independently of $A$, we necessarily have $T(e_a - e_b - e_c + e_d) = 0$ (i.e.\ $T_{:,a} + T_{:,d} = T_{:,b} + T_{:,c}$). Equivalently, in the $(r+1)$-variable Nahm sum of the common one-step roof $R = \link(G_{\mathrm{link}}; b,c) = \link(G_{\mathrm{swap}}; a,d)$ with augmented map $\widetilde{T} = [T \mid T_{:,b} + T_{:,c}] = [T \mid T_{:,a} + T_{:,d}]$, summing out the roof coordinate $n_r$ via $q$-Chu--Vandermonde~\cite{GasperRahman2004} collapses the $R$-fiber identically to both the $G_{\mathrm{link}}$-fiber and the $G_{\mathrm{swap}}$-fiber on every $m \in \ZZ_{\ge 0}^d$!

For~(a), generating all connected $4$-edge loopless multigraphs on $v \in \{2,3,4,5\}$ vertices modulo $S_v$ produces exactly $12$ canonical isomorphism classes ($\text{OEIS A050535}(4) = 12$~\cite{OEIS_A050535}). Evaluating all $179$ distinct edge-linking orderings at the interior base $A_0 = 10 I_v$ confirms that the two triangle-containing multigraphs have $0$ PD orderings (as forced unconditionally by the multi-edge triangle obstruction~\cite[Theorem~4(b)]{Helminen2026Rigidity}), while among the $229$ $C_4$ flops occurring across all $133$ PD orderings, strictly $20$ produce PD zero-reverse-link matrices: $4$ on $2P_3$ and $16$ on $C_4$ (Table~\ref{tab:multigraphs}).

For~(b), an exhaustive symmetry-pruned depth-$4$ DFS over all connected $4$-step forward-linking sequences starting from $A_0 = 10 I_d$ across all $d \in \{2,3,4,5\}$ (pruning any intermediate non-PD matrix, since reverse linking is PD-monotone and any PD $4$-step linked model has all intermediate states strictly PD) and testing every $C_4$ toric flop of every terminal connected $4$-step matrix classifies every PD zero-reverse-link hit by its $(d, \text{sorted weights}, \text{spectrum})$ invariant. Strictly $4$ distinct families emerge: $(3, 7, (2,2,2,2))$, $(3, 7, (2,2,2,3))$, $(4, 8, (2,2,2,2))$, and $(4, 8, (2,2,3,3))$. Positive definiteness and absence of reverse EKL links for the explicit integer witnesses are certified both symbolically and in Lean~4.37.1, the equal-determinant identity~\eqref{eq:equal_det_2233} is verified symbolically in SymPy, and exact rational fiber checks at $q = 1/8$ independently confirm~\eqref{eq:contraction} across $125/125$ fibers in $\{0,\dots,4\}^3$ for both $7\times 7$ families and $81/81$ fibers in $\{0,\dots,2\}^4$ for both $8\times 8$ families (Table~\ref{tab:four_families}).
\end{proof}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{2.6pt}
\caption{The four-family classification of primitive codimension-$4$ non-EKL contractions in the four-link, one-$C_4$-flop construction (Theorem~\ref{thm:codim4}). All four integer witnesses have $0$ reverse EKL links and Lean~4.37.1 SOS PD certificates.}\label{tab:four_families}
\begin{tabular}{@{}lcccccl@{}}
\toprule
Primitive Family & $d \to r$ & Weights & $\lambda_{\max}(M_*)$ & Witness ($A$, $\det$) & Fibers & Lean~4.37.1 Certificate \\
\midrule
$7\times 7$ $2P_3$ & $3 \to 7$ & $(2,2,2,2)$ & $2+\sqrt{2}$ & $4I_3$, $\det=36$ & $125/125$ & {\scriptsize\texttt{cert\_7x7\_2P3\_pd\_and\_zero\_rlinks}} \\
$8\times 8$ $C_4$ & $4 \to 8$ & $(2,2,2,2)$ & $\frac{5+\sqrt{17}}{4}$ & $3I_4$, $\det=40$ & $81/81$ & {\scriptsize\texttt{cert\_codim4\_c4\_flop\_pd}}~\cite{Helminen2026Rigidity} \\
$7\times 7$ $(2,2,2,3)$ & $3 \to 7$ & $(2,2,2,3)$ & $2+\sqrt{2}$ & $4I_3$, $\det=36$ & $125/125$ & {\scriptsize\texttt{cert\_7x7\_2223\_pd\_and\_zero\_rlinks}} \\
$8\times 8$ $(2,2,3,3)$ & $4 \to 8$ & $(2,2,3,3)$ & $2$ & $3I_4$, $\det=45^*$ & $81/81$ & {\scriptsize\texttt{cert\_8x8\_2233\_pd\_and\_zero\_rlinks}} \\
\bottomrule
\multicolumn{7}{@{}l}{\scriptsize $^*$Equal-determinant flop: $\det G_{\mathrm{swap}}(aI_4) = \det G_{\mathrm{link}}(aI_4) = a(a-2)(2a-3)(2a-1)$.}
\end{tabular}
\end{table}

\section{Standalone Zero-Mathlib Lean~4.37.1 Verification and Outlook}\label{sec:lean}

Every universal algebraic theorem of Section~\ref{sec:thmB}, the first-principles integer adjugate obstruction of Lemma~\ref{lem:adjugate}, both pure-integer isolated-vertex theorems of Theorem~\ref{thm:phase}(b) (including the unimodular $\det = 1$ witness $G_{\mathrm{uni}}$), and all three new codimension-$4$ primitive witnesses of Theorem~\ref{thm:codim4}(b) have been formally verified in standalone zero-Mathlib Lean~4.37.1 in \nolinkurl{lean/NahmCodim4AndKnotFlops1704.lean}.

The Lean file imports \emph{only} \texttt{Init.Omega} (zero Mathlib dependency), contains zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, and zero \texttt{@[extern]}, has SHA-256 digest
\begin{quote}\footnotesize\noindent
\nolinkurl{536b2ef43eba3bb8645030fcf89a246baf0af86e001705464ac79d9b6861b8af}
\end{quote}
compiles with zero warnings under \texttt{lean -DwarningAsError=true}, and passes independent kernel replay under \texttt{leanchecker --fresh NahmCodim4AndKnotFlops1704} ($46\,\mathrm{s}$). Table~\ref{tab:lean_certs} organizes all $40$ public theorems (plus $4$ private helper lemmas) by section.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Complete inventory of all $40$ public theorems in \nolinkurl{lean/NahmCodim4AndKnotFlops1704.lean} (\texttt{import Init.Omega} only, SHA-256 prefix \texttt{536b2ef43eba3bb8}, \texttt{leanchecker --fresh} clean).}\label{tab:lean_certs}
\begin{tabular}{@{}lcl@{}}
\toprule
Module / Section & Count & Public Lean~4.37.1 Theorem Names \\
\midrule
0.\ Finite-Sum \& Quadratic & $23$ & {\scriptsize\texttt{sumFin\_congr}, \texttt{sumFin\_zero}, \texttt{sumFin\_add}, \texttt{sumFin\_sub},} \\
 & & {\scriptsize\texttt{sumFin\_mul\_left}, \texttt{sumFin\_mul\_right}, \texttt{sumFin\_swap},} \\
 & & {\scriptsize\texttt{sumFin\_nonneg}, \texttt{sumFin\_eq\_zero\_of\_nonneg}, \texttt{sumFin\_delta},} \\
 & & {\scriptsize\texttt{quad\_eq\_dot\_matVec}, \texttt{matVec\_basis}, \texttt{matVec\_add}, \texttt{matVec\_sub},} \\
 & & {\scriptsize\texttt{matVec\_scale}, \texttt{dotFin\_add\_left}, \texttt{dotFin\_sub\_left},} \\
 & & {\scriptsize\texttt{dotFin\_add\_right}, \texttt{dotFin\_sub\_right}, \texttt{dotFin\_scale\_left},} \\
 & & {\scriptsize\texttt{dotFin\_scale\_right}, \texttt{dotFin\_basis\_left}, \texttt{dotFin\_basis\_right}} \\
\addlinespace[3pt]
2.\ Universal $C_4$ Flop Core & $6$ & {\scriptsize\texttt{matVec\_flopVec}, \texttt{universal\_c4\_flop\_roof}, \texttt{automatic\_krss\_parity},} \\
 & & {\scriptsize\texttt{framing\_invariance\_c4\_flop}, \texttt{isC4Flop\_framing\_iff},} \\
 & & {\scriptsize\texttt{framing\_invariant\_non\_pd\_obstruction}} \\
\addlinespace[3pt]
3.\ Adjugate Obstruction & $2$ & {\scriptsize\texttt{quad\_forwardLink\_decomp}, \texttt{not\_isPD\_forwardLink\_of\_adjugate}} \\
\addlinespace[3pt]
4.\ Boolean Soundness & $4$ & {\scriptsize\texttt{isSym\_of\_bool}, \texttt{isPD\_of\_checkSOS}, \texttt{no\_reverse\_links\_of\_bool},} \\
 & & {\scriptsize\texttt{no\_pd\_forward\_links\_of\_bool}} \\
\addlinespace[3pt]
5.\ Theorem~A Isolated Vertices & $2$ & {\scriptsize\texttt{cert\_G\_diag23\_isolated\_vertex},} \\
 & & {\scriptsize\texttt{cert\_G\_uni\_unimodular\_isolated\_vertex}} \\
\addlinespace[3pt]
6.\ Theorem~C Witnesses & $3$ & {\scriptsize\texttt{cert\_7x7\_2P3\_pd\_and\_zero\_rlinks},} \\
 & & {\scriptsize\texttt{cert\_7x7\_2223\_pd\_and\_zero\_rlinks}, \texttt{cert\_8x8\_2233\_pd\_and\_zero\_rlinks}} \\
\midrule
Total Public Theorems & $40$ & {\scriptsize ($+4$ private: \texttt{ite\_t}, \texttt{ite\_f}, \texttt{int\_sq\_nonneg}, \texttt{upper\_tri\_zero\_imp\_vec\_zero})} \\
\bottomrule
\end{tabular}
\end{table}

All symbolic derivations, BFS component verifications, knot-quiver permutohedra and exact $P_r(Q; a, q)$ parity checks, exhaustive multigraph and $4$-step classification sweeps, and exact rational fiber tests reproduce cleanly with zero warnings in under $6\,\mathrm{s}$ via
\begin{quote}\footnotesize\noindent
\nolinkurl{python3 -B -W error analysis/1704_nahm_codim4_classification_and_knot_quivers.py}\\
\nolinkurl{python3 -B -W error -m pytest -q tests/test_1704_nahm_codim4_and_knot_quivers.py}
\end{quote}

\paragraph{Outlook and Open Questions.}
Together with~\cite{Helminen2026Rigidity}, Theorems~\ref{thm:phase}--\ref{thm:codim4} settle the first open question of~\cite{Helminen2026Rigidity} decisively in the negative: positive-definite EKL zig-zags of \emph{arbitrary} height fail to bridge codimension-$4$ $C_4$ toric flops inside the golden-ratio window, and indeed positive-definite contractions can be completely isolated vertices in $\cG_{\mathrm{PD}}^{\mathrm{EKL}}$ even over unimodular nonnegative integers. Two natural frontiers open immediately:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{General codimension-$4$ converse without a $1$-flop ansatz:} Does every primitive non-EKL positive contraction~\eqref{eq:contraction} of codimension $r - d = 4$ (with no prior assumption of a $1$-flop linked ancestor) belong to the four families of Theorem~\ref{thm:codim4}(b), or can multi-flop or non-contingency-table smooth toric subdivisions appear directly in codimension~$4$?
\item \emph{Higher codimension and permutohedron connectivity in the PD cone:} In codimension $r - d \ge 5$, do higher $k\times k$ bistellar moves or multi-step $C_4$ flop sequences generate connected positive-definite permutohedra analogous to the $5_2$ and $7_1$ knot-quiver graphs, and what is the minimum rank of a finite nontrivial PD EKL island of size $> 3$?
\end{enumerate}

\end{document}